\documentclass[11pt]{article}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\bd}{\mathbb B_d}\newcommand{\vol}{\operatorname{vol}}
\newcommand{\capd}{\operatorname{cap}_d}
\title{Five snapshots distinguish clock drift from anisotropic propagation in three dimensions}
\author{John Tripodo}\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
Suppose each receiver counts how many point emissions have reached it. The emitters are anonymous and may overlap arbitrarily. Both the propagation ellipsoid and the spatial drift of the receiver clock are unknown. In dimension $d$, we recover both, together with the number of active emitters, from the mass, centroid numerator and second spatial moment of the count field at $d+2$ times. The number of times, unlike the number of emitters, cannot be reduced: with $d+1$ times, even adaptive randomized observations of every spatial polynomial moment up to any fixed degree cannot exactly recover a continuously unknown drift direction. At fixed nonzero drift magnitude and sufficiently large aperture relative to the permitted time horizon, the worst-case angular accuracy is no better than guessing. The data count overlaps rather than recording a union, parity or wave intensity. We give an observable test of whole-aperture capture and a separate bound for approximate reconstruction from individual count stations.
\end{abstract}

\section{The experiment and the threshold}

Let $p_i\in\R^d$ and $e_i\in\R$ be an unknown finite bank of emitter locations and emission times, $d\ge2$. Travel time is the constant quadratic norm $\|x\|_A=(x^\top A x)^{1/2}$, where $A$ is positive definite. The gate at receiver $x$ is $T+t+u^\top x$, with unknown common $T$, known increment $t$, and unknown subcritical covector $u$ satisfying $u^\top A^{-1}u<1$. The data behind each snapshot are
\[
 C_t(x)=\#\{i:e_i+\|x-p_i\|_A\le T+t+u^\top x\}.
\]
Thus three simultaneous arrivals count as three, not one. Coordinates and units of length and time are fixed. In the main theorem all $N\ge1$ sources are active at the first sample, and their full filled arrival regions lie in the detector at every sample. Zero initial ages are permitted. Section~\ref{sec:validation} replaces these advance assumptions by an observable certificate for the \emph{visible} bank.

\begin{theorem}[Temporal threshold]\label{th:main}
Any $d+2$ distinct gate times and the spatial integrals of $C_t$, $x C_t$ and $xx^\top C_t$ determine $A,u,N$. Conversely, fix any finite polynomial degree bound $k\ge1$ and any bounded gate horizon. There is a true finite-bank class in which $d+1$ adaptive temporal snapshots, even of \emph{all} degree-$\le k$ moments, fail to identify the orientation of $u$. This remains true with $A=I$, $N$ and gate ages known, an arbitrarily prescribed magnitude $0<|u|<1$, and randomized timing: for each such estimator there are physical worlds on which its probability of exact orientation recovery is zero.
\end{theorem}

In three dimensions the positive experiment consists of five times, each supplying ten real moment values, not five point receivers. If $A=I$ is already known, mass and vector first moment suffice. The lower does not cover a spatially resolved field or all degrees at once. No variable metric or arbitrary clock is inferred.

\paragraph{Related models.}
Extended volume in birth-and-growth theory already counts grains with multiplicity before impingement. Burger, Capasso and Pizzocchero \cite{bcp} study causal cones, stochastic nucleation and deterministic growth; Villa \cite{villa} studies mean extended volume and surface densities. Our object is a single deterministic realization, including its weighted spatial moments, rather than an expected transformed volume. Moment tensors and their translation and scaling laws are classical \cite{tensor}. Joint source and velocity estimation is likewise an established inverse problem, for example from wavefield arrival attributes \cite{gji} or boundary measurements of a wave equation \cite{ohe}. We do not introduce those data models or growth laws. The question here is how many \emph{complete time snapshots of anonymous count moments} distinguish one shared clock from one spatially anisotropic medium in the presence of unknown source positions and ages.

\section{Recovery without assigning any arrival to an emitter}

Write $\beta_i=e_i-T-u^\top p_i$ and $\delta=t-\beta_i$. Set
\[
 G=A-uu^\top,\quad v=G^{-1}u,\quad s=1+u^\top v,\quad
 D=sG^{-1},\quad K=\vol(\bd)\sqrt{\det D}.
\]
The subcritical condition gives $G\succ0$. At $\delta>0$, putting $y=x-p_i$ and completing the square shows that $\|y\|_A\le\delta+u^\top y$ is equivalent to
\[
 (y-\delta v)^\top D^{-1}(y-\delta v)\le\delta^2.
\]
There is no spurious negative branch: on the connected filled ellipsoid the affine right side of the original inequality is positive at $0$ and cannot vanish anywhere on the squared set. The result also holds up to null sets at $\delta=0$. Thus the volume is $K\delta^d$, the center is $q_i+tv$ with $q_i=p_i-\beta_i v$, and the covariance of a uniform point of that ellipsoid is $\delta^2D/(d+2)$. The last identity follows from the radial law and rotational invariance in the unit ball.

Write $V=\int C_t$, $M=\int x C_t$ and $S=\int xx^\top C_t$. On the active interval, linearity on overlaps gives
\[
 V=K\sum_i(t-\beta_i)^d,\qquad
 M=K\sum_i(q_i+tv)(t-\beta_i)^d .
\]
Brackets $[t^j]$ denote polynomial coefficients. The data give
\[
 L=[t^d]V=NK,\qquad
 v=[t^{d+1}]M/L,\qquad
 \bar\beta=-[t^{d-1}]V/(dL).
\]
To obtain the second moment of the \emph{velocity body}, not of the source cloud, translate the observations back by the recovered center velocity:
\[
 R=S-t(vM^\top+Mv^\top)+t^2vv^\top V
 =K\sum_i q_iq_i^\top(t-\beta_i)^d+
 \frac{KD}{d+2}\sum_i(t-\beta_i)^{d+2}.
\]
Let $F$ be the divided difference of order $d+1$ on the $d+2$ sampling nodes with mean $\bar t$. It annihilates the entire nuisance term in $q_iq_i^\top$, while $F[(t-b)^{d+2}]=(d+2)(\bar t-b)$, by subtracting the monic node polynomial from $(t-b)^{d+2}$. Hence
\[
 \boxed{\,D=\frac{F[R]}{L(\bar t-\bar\beta)}\,}.
\]
The denominator is positive. Although $R$ has degree $d+2$, its full interpolation would spend \emph{one unnecessary observation}: the relevant next coefficient is already fixed by the mean birth time. Finally
\[
 s=(1-v^\top D^{-1}v)^{-1},\quad
 u=sD^{-1}v,\quad A=sD^{-1}+uu^\top,\quad N=L/K .
\]
These identities follow directly from $s=1+u^\top v$ and $G=sD^{-1}$. If $A=I$, the simpler formula $u=2v/(1+\sqrt{1+4|v|^2})$ follows from $v=u/(1-|u|^2)$.

\section{Why arbitrarily many fixed spatial moments do not save a time}

Here is the mechanism behind the converse. If one could shift abstract moments independently, source information could cancel a change in the clock. The essential point is that sufficiently rich clouds of \emph{unweighted actual sources} can make all of these small changes jointly.

\begin{lemma}[Physical moment coordinates]\label{lem:moment}
For each finite $k\ge1$, there exists a cloud of distinct points in any prescribed open ball in $\R^d$ for which the vector of all nonconstant monomial sums through degree $k$ ranges over an open neighborhood, without changing the number of points.
\end{lemma}
\begin{proof}
Place a Cartesian grid of $k$ distinct coordinates on each axis inside the ball. A row dependence in the Jacobian of this moment map would give a polynomial $P$ of degree at most $k$ without constant term, with $\nabla P=0$ on the entire grid. Each partial has degree at most $k-1$ in each variable separately, so iterated interpolation forces $\nabla P=0$ identically, whence $P=0$. Freeze the coordinate directions outside an invertible minor and apply the inverse function theorem. Choose the resulting neighborhood small enough that all locations remain distinct.
\end{proof}

Take $d+1$ distinct positive gate-coordinate ages $a_i=-\beta_i$ at the time origin, one such grid group at each age, and fix Euclidean $A=I$ and $|u|=\sigma>0$. Source positions and times remain physical: any gate-origin center $q$ with age $a_i$ corresponds to $p=q-a_i v$ and $e=T-a_i+u^\top p$. Put a density on a small product box $B$ of the group-moment coordinates from Lemma~\ref{lem:moment}. The degree-zero group counts are fixed. Draw the direction $\theta=u/\sigma$ independently with a non-atomic spherical law. A common bounded aperture with enough room fully captures all these banks during the chosen bounded time horizon. Mass at every time is deterministic, since $K$ depends only on $\sigma$.

Let $b$ be the number of nonconstant monomials of degree at most $k$. At a fixed gate $t$, the $b$ measurements are affine in the $b(d+1)$ group-moment coordinates $X$. Indeed, for a monomial $x^\alpha$, expand the moment of $q+tv+(t+a_i)D^{1/2}Z$, where $Z$ is uniform in $\bd$. The coefficient of the coordinate $\sum q^\alpha$ at age $a_i$ is $K(t+a_i)^d$; all other terms use lower monomial degrees. For $d+1$ distinct times the stacked linear map is therefore block triangular by monomial degree, with diagonal blocks $K[(t_j+a_i)^d]_{ji}$. Each block is invertible by two elementary interpolations: the age polynomials $(t+a_i)^d$ form a basis by Vandermonde, and distinct time evaluations separate that basis. Its determinant is independent of $\theta$. Any prefix of distinct times also has full row rank.

\paragraph{Randomized timing.}
Condition on the random seed. Simulate duplicate requests without new measurements and pad any early stop by fresh times from a fixed infinite subset of the interval, giving the observer the full moment vector each time. At each stage, conditioned on the history, the next time is fixed. If $X$ has a density on the affine fiber of previous observations, the new affine map is surjective on its tangent kernel by full prefix rank. Orthogonal coordinates and ordinary linear Fubini give both a density for the next measurement and, for almost every such value, a density on the new fiber. Starting with the unconditional density on $B$ and iterating shows that the concatenated observation has a Lebesgue density for each fixed $\theta$ and seed. Measurability can be seen by choosing the first nonzero ordered minor at each step. This proof takes no derivatives of the adaptive timing rule. Therefore the joint law of the direction, seed and measured transcript is absolutely continuous relative to the product of the spherical law, seed law and transcript Lebesgue measure. The graph of any proposed exact orientation is product-null (each direction section at fixed seed and transcript is at most one point). This proves Theorem~\ref{th:main}.

\section{An angular lower bound at fixed nonzero speed}

Zero probability of \emph{exactly} estimating a continuous parameter does not by itself imply poor angular accuracy. The next result establishes that stronger conclusion in a specified scale regime. Let $\capd(\alpha)$ be the relative area of a radius-$\alpha$ spherical cap.

\begin{theorem}[Sharp scale-uniform obstruction]\label{th:minimax}
Fix the finite degree $k$, bounded admissible time horizon and $0<\sigma<1$. For every $\eta>0$, there is one sufficiently large but finite \emph{known} detector and a distribution of physical clouds such that, with $d+1$ adaptive snapshots, the angular success probability at accuracy $\alpha$ is at most $\capd(\alpha)+\eta$ for a uniform direction. With the two equally likely fixed alternatives $\pm\sigma e_1$, correct sign has probability at most $(1+\eta)/2$. The same construction works for all randomized rules. Over the class permitting these detector scales, worst-case performance therefore cannot exceed uniform guessing. This is not an assertion at every preassigned aperture-to-time ratio.
\end{theorem}

\begin{proof}
Scale every gate-origin position from the moment-coordinate box by $H$, with $H$ known. Divide each measured monomial of degree $|\alpha|$ by $H^{|\alpha|}$, an invertible recoding. Keep $X$ as the original unscaled group moments, uniformly distributed over a closed product box inside the local sections of Lemma~\ref{lem:moment}. In the normalized expansion, the copy of $X_{i,\alpha}$ still has coefficient $K(t+a_i)^d$. Every term from a lower $\gamma$ acquires $H^{-|\alpha-\gamma|}$, multiplying $X_{i,\gamma}$ and a polynomial in $t$ with uniformly bounded coefficients for all directions at magnitude $\sigma$. Thus all dependence on direction is suppressed by at least $1/H$. A known ball captures all true clouds and their filled echoes for each finite $H$.

For completeness, keep the volume factors in the adaptive density calculation. Along a fixed history let $B_r$ stack the first $r$ affine linear parts, let $A_r$ be the newest block, and write $J(B)=\sqrt{\det BB^\top}$, $J(B_0)=1$. Orthogonally subtracting the row projection of $A_r$ on the preceding rows proves
\[
 J(A_r|_{\ker B_{r-1}})=J(B_r)/J(B_{r-1}).
\]
Iterated linear changes of variables on the successive fibers telescope these factors; for an augmented full transcript $y$ the density at a fixed seed equals
\[
 \frac{{\bf1}_{B}(X_\theta(y))}{\vol(B)\,|\det B_{d+1,\theta}(y)|}.
\]
Here $X_\theta(y)$ solves the one square system on its realized times; unused histories can have measurable default times, always distinct after padding. The denominator is identical for all directions at this $y$ by the diagonal-block calculation.

Fix a reference direction and its outcome $y$ from $X\in B$. At any other direction the corresponding solution $X_\theta(y)$ differs from $X$ by at most $C/H$ in maximum norm, \emph{uniformly even for clustered adaptive nodes}. To prove this, match each monomial in increasing degree. After matching lower degrees, before changing the present-degree group moments the residual is a polynomial of degree at most $d+k$ with coefficient norm $O(H^{-1})$, by the suppressed expansion and induction. Reduce it modulo the monic product of the $d+1$ realized node factors. Long division in fixed degree and bounded nodes gives a degree-$\le d$ remainder with coefficients still $O(H^{-1})$, without division by node differences. Represent it with the correct sign in the fixed age basis $(t+a_i)^d$ to correct the current group moments by $O(H^{-1})$. Different same-degree monomials do not interfere. This proves the uniform estimate.

At every reference transcript from the box eroded by $C/H$ in every coordinate, all rival solutions still lie in $B$, and are therefore physically attainable. By the common determinant the pushforward of normalized Lebesgue measure on that inner box is a \emph{common submeasure} of every direction's transcript law. Its mass is at least $1-\eta$ for one finite $H$ large enough, irrespective of seed or rule. The law of the transcript on this common part reveals no direction: uniform angular success is at most the spherical cap fraction there, or one half for the binary prior. Bounding success by one on the remainder gives the estimates. Averaging over seeds and then worlds yields the corresponding worst-case bounds; guessing uniformly supplies the reverse scale-uniform bound.
\end{proof}

\section{What the detector itself can certify}\label{sec:validation}

Let the detector be an open ball $\Omega$, with $d+2$ equispaced times $t_0,\ldots,t_{d+1}$ separated by $h>0$. Initially we need not know whether the count includes clipped fronts, late births, or invisible emitters.

\begin{corollary}[An observable acceptance gate]
Write $V_j=\int_\Omega C_{t_j}$. If
\[
 \int_{\partial\Omega} C_{t_{d+1}}\,dS=0,\qquad
 V_{d+1}>0,\qquad \Delta_h^{d+1}V_0=0,
\]
then Theorem~\ref{th:main} applies to the positive-volume visible sources, without any advance source list. It identifies $A,u$ and their count, not the number of additional sources that were never visible.
\end{corollary}
\begin{proof}
Filled sets are nested in time by their original inequality. A final ellipsoid of positive volume on both sides of the aperture boundary contains a segment crossing it between two strict interior points. This gives a relatively open boundary patch of strictly positive count, impossible by nonnegativity. Every visible final ellipsoid is therefore fully captured up to null sets; all the others have zero earlier and later measured volume in this window. The visible $V_j$ are sums of $K(t_j-\beta)_+^d$. The $(d+1)$st forward difference of a summand divided by $K$ is
\[
 d!\int_{[0,h]^d}{\bf1}\{\,0<\beta-t_0-\textstyle\sum s_j<h\,\}\,ds .
\]
This follows by applying the fundamental theorem of calculus $d$ times and taking the remaining difference of two step functions. It is positive precisely for $\beta\in(t_0,t_{d+1})$; take all $s_j$ close to $(\beta-t_0)/(d+1)$. Different births cannot cancel. A birth at the first time obeys the polynomial at all samples; one at the last contributes zero measured volume. The boundary test concerns the actual physical surface count, not the trace of an arbitrary interior representative or a finite set of boundary probes.
\end{proof}

\paragraph{What finitely many stations can do.}
Conditional on capture and activation, fix a bounded detector of known volume, $h>0$, $D\succeq aI$ and $1-v^\top D^{-1}v\ge b>0$. At $d+2$ equispaced times, $O(\varepsilon^{-2}\log(1/\delta))$ independent uniform receiver positions suffice to estimate $A,u$ to error $\varepsilon$ with probability $1-\delta$, with constants depending on the displayed margins, detector, $d,h$, not on the number or separation of sources. To see this, estimate the integrals by sample means times detector volume, reusing the same positions at each time. Since $0\le C_t/N\le1$ and positions are bounded, Hoeffding concentration holds simultaneously for all mass, vector and quadratic entries divided by $N$; the estimator itself never uses $N$. Set the time origin to the first gate. Then $L=\Delta_h^d V/(d!h^d)$ and
\[
 L(\bar t-\bar\beta)=hL+\frac{\Delta_h^{d-1}V}{d!h^{d-1}}\ \ge hL.
\]
The first denominator divided by $N$ is at least $\vol(\bd)a^{d/2}$. If the detector lies in a ball of radius $R_0$, full capture gives $\lambda_{\max}(D)\le[R_0/((d+1)h)]^2$ from the final ellipsoids' diameters. The reconstruction formulas are smooth on a fixed neighborhood of the compact normalized data class with these margins. Thus moment error passes through with a uniform Lipschitz factor. This estimates $A$ and $u$, not the exact integer $N$ uniformly by sampling, and it does not certify a zero boundary scan from finitely many positions.

\section*{Discussion}
The clean gap is between more \emph{times} and more \emph{spatial moments}. In three dimensions, five times suffice even with an unknown medium; at four times no fixed polynomial bandwidth removes worst-case source ambiguity. Conversely, even a complete time series of degree-one moments does not separate sources born together. For a simultaneous group of $m$ unweighted sources the exact resolving spatial degree is $m$: the atom of the $(d+1)$st temporal derivative of $\int P(x)C_t(x)\,dx$ gives $Kd!\sum_iP(p_i)$ at that birth. Degree $m$ recovers every projected list of $m$ coordinates by Newton's identities, hence the finite multiset. For sharpness put the roots of a simple real-rooted monic degree-$m$ polynomial on a line, and replace its constant term by a small nonzero perturbation preserving simplicity and reality. The two lists have identical power sums through $m-1$. Translating and averaging any degree-$\le m-1$ polynomial over a common expanding ellipsoid leaves its degree in each original root at most $m-1$, so the complete time traces agree for actual distinct point banks. This is a separate full-time, observed-birth statement, assuming the shared medium is known or calibrated; it is not needed for the temporal threshold. The algebra here is classical multisymmetric-function and finite-rate-of-innovation territory \cite{vaccarino,fri}. Applications that supply only a union, wave intensity or parity must first establish a different observation model.

\section*{Research process}
John Tripodo directed the research and selected the questions. AI systems contributed substantially to the mathematics, proof development, checking and writing. This manuscript has not undergone journal peer review.


\begin{thebibliography}{9}\small
\bibitem{bcp} M. Burger, V. Capasso and L. Pizzocchero, \emph{Mesoscale averaging of nucleation and growth models}, Multiscale Modeling \& Simulation 5 (2006), \href{https://doi.org/10.1137/050626120}{doi:10.1137/050626120}.
\bibitem{villa} E. Villa, \emph{A note on mean volume and surface densities for a class of birth-and-growth stochastic processes}, \href{https://arxiv.org/abs/0710.2751}{arXiv:0710.2751}.
\bibitem{tensor} D. Hug and R. Schneider, \emph{Tensor valuations}, \href{https://home.mathematik.uni-freiburg.de/rschnei/Tensorvaluations.Chap2.pdf}{authors' chapter}.
\bibitem{gji} L. Diekmann, B. Schwarz, A. Bauer and D. Gajewski, \emph{Source localization and joint velocity model building using wavefront attributes}, Geophysical Journal International 219 (2019), 995--1007, \href{https://academic.oup.com/gji/article/219/2/995/5539537}{journal article}.
\bibitem{ohe} T. Ohe, H. Inui and K. Ohnaka, \emph{Real-time reconstruction of time-varying point sources in a three-dimensional scalar wave equation}, Inverse Problems 27 (2011), \href{https://doi.org/10.1088/0266-5611/27/11/115011}{doi:10.1088/0266-5611/27/11/115011}.
\bibitem{vaccarino} F. Vaccarino, \emph{The ring of multisymmetric functions}, \href{https://arxiv.org/abs/math/0405490}{arXiv:math/0405490}.
\bibitem{fri} M. Vetterli, P. Marziliano and T. Blu, \emph{Sampling signals with finite rate of innovation}, IEEE Transactions on Signal Processing 50 (2002), \href{https://doi.org/10.1109/TSP.2002.1003065}{doi:10.1109/TSP.2002.1003065}.
\end{thebibliography}
\end{document}